\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,xcolor}
\definecolor{ink}{RGB}{23,61,89}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={A Tensor-Torsor Approach to Matrix Multiplication},pdfauthor={Alexander Kolpakov}]{hyperref}
\newtheorem{theorem}{Theorem}

\title{\color{ink}A Tensor--Torsor Approach to\\Matrix Multiplication}
\author{Alexander Kolpakov}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give two constructions for dense matrix multiplication.
The first arranges eight block products on six cyclic torsors.
A weighted sum cancels the unwanted terms. Together with an
order-four recursion, this gives a circuit for every integer
order $n\ge8192$ using at least $24.17\%$ fewer real operations
than any standard Strassen tree in our comparison class.
The trees may choose their stopping depths independently.

The second construction groups the products of a LITA tensor
by cyclic translation. At order 10240 we keep 127 shared blocks
per input and recompute 360. The resulting schedule fits in
1975 MiB. On an Apple M5 it beat two-strip Strassen in 23 of
24 rounds on three fresh FP32 input pairs. The median paired
saving was $10.83\%$ of GPU time. The largest relative Frobenius
errors were $3.53\cdot10^{-5}$ and $7.29\cdot10^{-6}$ respectively.
On two NVIDIA RTX A6000s the cyclic schedule lost at 10240
and saved about $10\%$ at 20480 with cuBLAS leaves and a
larger workspace. At 40960 on one card it saved $19.47\%$
against two-strip Strassen and $35.05\%$ against direct cuBLAS.
\end{abstract}

\section{Sharing the sums in a matrix product}
Strassen showed how to multiply two matrices in seven block
products where the ordinary rule takes eight \cite{strassen}.
The seven products cost us eighteen block additions. When several block products need the same sum, how should
we arrange them so that we can form it just once?

A tensor decomposition gives us three lists. Two tell us which
linear combinations of the input blocks to multiply. The third
tells us how to distribute each product over the output.
A useful way to read the lists is to look for a group of terms
that all use the same sum. Computing it once saves arithmetic.
Keeping it until the last use takes space.

Consider ten positions around a circle. The triples $027$ and
$257$ look different until we add five to each digit modulo ten.
The first becomes the second, and both contain the pair $27$.
Any sum attached to that pair can serve both triples. Later we
will use this half-turn to organize actual matrix products.

The circle is an example of a \emph{torsor}. For any two points
there is exactly one group element taking the first to the
second. We may choose any point as zero. Once we have chosen
it, we must translate the indices in all three lists together.

We first use a common set of coordinates to arrange cancellations
in the multiplication tensor. The payoff is an arithmetic bound
that holds at every integer order from 8192, including orders
just beyond a convenient block size. We then turn to a different
tensor and use translations to put products with shared operands
in the same batch. Here the payoff is a complete product under
a two-GiB memory budget, with blocks large enough to use an
efficient dense kernel. On NVIDIA we can watch the balance
change as the blocks grow. The linear maps cost more than the
multiplications save at first. Doubling the order reverses the
comparison.

\section{The choice of comparison}
A library call gives a useful starting point for a programmer.
Strassen gives us a second control. We can vary the depth of
recursion, the size of a packed panel and the multiplication
kernel at the leaves. Each choice affects the comparison.

\paragraph{The shape of the product.}
Benson and Ballard \cite{bb} generated parallel programs for a
range of small bilinear formulas. In their experiments Strassen
was usually the strongest choice for square products. Other
formulas overtook it on some rectangular shapes. For example,
on products of shape $N\times1600$ by $1600\times N$ their
$4\times2$ by $2\times4$ scheme improved performance by
about $5\%$ over Strassen and $10\%$ over MKL in their
sequential study. This makes
geometric sense. When an index is short, dividing all three
indices by two at each step can leave a particularly awkward
inner product. A rectangular formula can spend its splits
elsewhere. A win on that workload is useful in its own right.
Here we ask about dense squares.

\paragraph{The quality of the control.}
Huang, Smith, Henry and van de Geijn \cite{blis} showed how to
use the packing buffers already present in BLIS to implement
Strassen. A sum such as $A_{11}+A_{22}$ can be written straight
into the format the multiplication kernel wants. Writing the sum
to a temporary matrix and then reading it back to pack it
would make the very same seven-product identity look worse.
For this reason we give the Strassen program a choice of strip
width and loop settings, and count the work of packing on both
sides.

\paragraph{The machine and compiler.}
Fawzi et al.\ \cite{at} timed AlphaTensor decompositions on a
V100 GPU and a TPU v2. Their hardware search targeted order 8192.
Figure~5 puts the standard multiplication on each device at the
baseline. Their optimized formulas also ran faster than two
levels of Strassen in that comparison. The authors trace
some of the gain to operations that XLA could fuse. This is
particularly relevant here. A denser formula can run faster
if its extra additions happen while the operands are already
in registers. Conversely, saving a multiplication can be a poor
bargain if it forces a round trip through a large array.

In the experiments below we report the matrix shape, the leaf
size and the work included in each clock. In particular we
compare the six-torsor circuit both with Strassen at a common
leaf size and with a shallower tree using the system library.

\section{How to share a product}
Consider just the upper left corner of a two-by-two block product.
It reads $A_{00}B_{00}+A_{01}B_{10}$. We might try to save a
multiplication by forming
\[
 (A_{00}+A_{01})(B_{00}+B_{10}).
\]
Now we owe two corrections. If we compute them separately we have
made the problem harder. The useful question is whether we can make
them vanish while computing the other three corners.

Strassen's answer uses seven carefully chosen products for the
whole square \cite{strassen}. We will keep all eight terms in view.
We give each term a row in a table. A row says where to put each
block on a grid. At a grid point we add the blocks that arrive
there, multiply the two sums, and distribute the result among
the output blocks. A single multiplication can contribute to several
corners. The bill comes due in all those sums.

The following construction draws on tensor contraction
aggregation \cite{aggregate}. We start with a single coordinate
because it explains why most cross terms vanish.
\section{A filter with four points}
Let $Z$ be a matrix of arbitrary test values. To recover $AB$ it
suffices to compute
\[
 \sum_{i,h,j} A_{ih} B_{hj} Z_{ij}
\]
as a linear form in $Z$. The coefficient of $Z_{ij}$ is precisely
the entry we want. Call $A,B,Z$ slots $0,1,2$. The index $h$
belongs to the first two slots. How can we force the two copies
of $h$ to agree?

Start with a single binary digit. Give it a coordinate with four
possible values $0,1,2,3$. Weight the
values by $(1,-1,1,-1)$. Use the following columns to represent
the two digits in the first and second slots. The third slot
ignores this coordinate and uses the constant column of ones.
\[
\begin{array}{c|rr|rr}
 & A_0&A_1&B_0&B_1\\\hline
0&0&0&-1&-1\\
1&1&-1&0&0\\
2&1&0&1&0\\
3&0&1&0&-1
\end{array}
\]
Multiply two columns entry by entry and sum with the indicated
weights. $A_1$ and $B_1$ meet only at 3, where the two minus signs
give one. $A_1$ and $B_0$ never meet. The other two pairings work
the same way. Each column alone has weighted sum zero.

The last property is the useful surprise. Suppose we mix rows of
our table and two slots both ignore this coordinate. Only a lone
column remains, so the term vanishes. If all three ignore it the
weights themselves sum to zero. With several coordinates we multiply
their weights. A single failed coordinate kills the whole term.

\section{Eight products on six coordinates}\label{sixcase}
Each matrix index now consists of a block bit and two digits.
We give the six coordinates names, or labels. Two serve the column,
two the row and two the inner index. We can change which labels serve which index
from one block product to the next. This freedom is what makes
the filter useful. We choose an origin on each circle once and
use it consistently across the three slots. The filter needs
only a common numbering and weights summing to zero. The cyclic
order becomes useful when we schedule the sums.
\paragraph{The core identity.}
Fix a digit length $t\ge2$ and set $q=2t^2$. Use the pairing
$\sum A_{ih}B_{hj}Z_{ij}$, so the third slot is indexed in the
same order as the output. Each digit ranges from 0 to $t-1$. The three block bits are $c=(j_0,i_0,h_0)$.
Slot $s=0,1,2$ ignores bit $s$. Make six labels $(g,b)$, with
$g$ modulo three and $b$ a bit. At each label take a cyclic torsor
of $t+2$ points, numbered $0,\ldots,t+1$ from a chosen origin.
Use common weights $\omega_y=(-1)^y$ for even $t$, and
$\omega=(-(t+1),1,\ldots,1)$ for odd $t$. They sum to zero.

For a block triple $c$ put $\epsilon=(-1)^{\sum c_i}$ and
$x_s=\bigoplus_{i\ne s}c_i$. Form the ordered omission pair
\[
 O_s(c)=((s,x_s),(s+\epsilon,1-x_{s+\epsilon})),
\]
reversing the displayed order when $\epsilon=-1$. Slot $s$ omits
its own pair, using constant one there. The four active labels
for the two ordered digit pairs are $(O_1,O_2)$ in $A$,
$(O_2,O_0)$ in $B$ and $(O_1,O_0)$ in $Z$.
For a label with active slots $r<h$ list the points outside
$\{r,h\}$ in increasing order as $v_i$. In these slots use respectively
the columns
\[
 e_{v_i}-(\omega_{v_i}/\omega_h)e_h,\qquad
 e_{v_i}/\omega_{v_i}-e_r/\omega_r .
\]
Each has weighted mean zero. Their weighted pairing at digits $i,j$
is $\delta_{ij}$. In each slot transform the indicated block along
its four active labels and sum its eight contributions over $c$.
When $\epsilon=-1$, multiply each input contribution by
$(-1)^{x_1}$. Leave the test and all contributions with
$\epsilon=+1$ unchanged.
Multiply the three sums at each point of the sixfold product and
sum with product weights.

To check this construction, expand over $8^3$ choices of one code
per slot. Any label omitted at least twice gives zero by the mean
or the total weight. Thus only triples partitioning the six labels
by their omissions can survive. The eight equal-code triples give
the required contractions by the pairings. Here is a finite
verification of the other terms, also implemented in
\texttt{cycle\_bound.py}. For each surviving triple of codes $(u_0,u_1,u_2)$
renumber the labels in the order
$O_0(u_0),O_1(u_1),O_2(u_2)$. Record the three block choices
(delete bit $s$ from $u_s$) and all nine ordered pairs
$O_j(u_s)$ after renumbering. The mixed triples give four
records, each occurring twice with opposite signs.

For example, take the codes $(000,101,011)$ in slots $A,B,Z$.
Their partners are $(100,111,010)$. In each slot only the
ignored bit has changed. Number the labels $(g,b)$ by $2g+b$.
The permutation
\[
 \begin{array}{c|rrrrrr}
 \text{old}&0&1&2&3&4&5\\
 \text{new}&4&5&1&0&2&3
 \end{array}
\]
carries the nine ordered pairs of the first triple to those of
the second. The same blocks meet in the same digit order with
the same weights. The first product has sign $+1$ and the
second has sign $-1$. Each of the four pairs cancels this way.

\paragraph{From a test to an output.}
Write the three transformations as $U,V,W$. At the scalar level
the answer is
\[
 W^{\mathsf T}\bigl(\Omega ((UA)\odot(VB))\bigr),
\]
where $\Omega$ is diagonal with the product weights and $\odot$
multiplies corresponding entries. With square blocks of side $m$,
each such multiplication becomes an ordinary matrix product in
the given order. The linear maps act entry by entry.

We count an addition, subtraction or multiplication as one real
operation. Copies and changes of sign are free. With even $t$
all the nonzero coefficients above are signs. A column transform
copies the digits into their own positions and forms one signed
sum at the remaining active position. This costs $t-1$ additions.
For odd $t$ we also count the required scales.

There is a quick way to price the transpose. Draw a wire for every
use of a value, including each final output. A circuit with $E$
wires, $I$ inputs, $J$ internal nodes and $L$ output terminals
uses $E-J-L$ additions by summing the incoming degrees minus one.
Reverse every wire and sum again to get $E-J-I$. We discard unused
nodes before counting and assume every input is used. The difference
is $L-I$. This is why the number of points reappears in the cost
of collecting the output.
\paragraph{Why six?}
Two digits per index give six coordinates. There is also a
reason to stop there. For eight rows partitioning a common
label set into three nonempty omissions of fixed sizes, count
the triples of rows whose chosen omissions partition the set.
On five labels at least 26 triples survive. On six, with two
omissions per slot, the minimum is ten, including the eight
diagonal terms. Requiring distinct omission pairs covered by
two vertices in each slot raises the minimum to 16
\cite[Section 11]{long}. Our cycle accepts those eight mixed
terms because it can cancel them and form just two partial
sums per slot. The proof below needs only the explicit cycle.
\section{Letting Strassen choose when to stop}
A fair arithmetic control must be free to stop at different
depths in different parts of the matrix. We count each real
addition, subtraction, multiplication or nonunit scale once.
A fused multiply-add counts twice. Signs and copies are free.

\begin{theorem}\label{cycles}
For every integer $n\ge8192$ there is a circuit for the real
$n\times n$ product saving at least $24.17\%$ against every
standard Strassen tree defined below. If we lower the charge
for the linear maps from 18 block additions to 15 or 12,
the guarantees become $20.41\%$ and $16.27\%$, respectively.
\end{theorem}

\subsection{A lower bound for the competitor}
For a rectangular product of shape $(x,y,z)$ the inner dimension
is $y$. Put $c=6$ for standard Strassen, $5$ for the Winograd
charge or $4$ for the further discount. Write $a=c-1$.
A tree may stop at cost $(2y-1)xz$, pad any dimensions for free
and pay the padded cost, or divide the triples into disjoint
rectangular boxes. For boxes $(x_i,y_i,z_i)$ charge at least
$\sum_i x_i z_i-xz$ additions to combine the useful outputs.
A binary split makes seven independent children of at least
the rounded-up half dimensions $A,B,C$ and pays
\[
 a(AB+BC+AC)+3AC
\]
for its maps. At $c=6$ these are the usual five sums on each
input and eight on the output. This model excludes arbitrary
sharing between children below those charges.

Put $r=7/8$ and $u=7/4$. A lower bound on every such tree is
\[
 H(x,y,z)=\min_{j\in\mathbb Z_{\ge0}}\left\{2xyz\,r^j+
 \tfrac a3(xy+yz+xz)(u^j-1)\right\}-xz .
\]
To see this, induct on the tree. Depth zero gives the stopping
cost. Each branch increases with $y$. For $y\ge1$ the slope
in $x$ is at least $z(r^j+u^j-2)\ge0$ since $ru>1$.
The same holds in $z$. Thus padding is harmless. At exact
halves the split charge plus seven copies of the bound gives
the minimum restricted to $j\ge1$ by substitution. Round $y$
up first and then the other axes. Finally $(H+xz)/(xyz)$
is nonincreasing in each dimension, so summing the shifted
costs of boxes by volume proves the partition case.

Abbreviate $H(s,s,s)$ by $H(s)$ and put
\[
 D(s)=H(s)+cs^2=\min_{j\ge0}\{2s^3r^j+as^2u^j\}.
\]
Successive differences have the sign of $6a\,2^j-2s$.
For $s\ge16$ the minimizing depth therefore increases by
two when we multiply $s$ by four, giving $D(4s)=49D(s)$.

\subsection{What the cycle costs}
\paragraph{Counting the maps.}
Put $z=t-1$. A leaf in slot $s$ requires its four active coordinates
to differ from $s$. The eight omission edges in that slot join
each of its own two labels to each of the other four. Group the
leaves by their omitted own label, forming two stars. For a star
sum the live leaves once on the other five coordinates. At a full
point needing both stars add them. Retain a point if every slot
has at least one live leaf. The following rows give coefficients in
ascending powers of $z$.
\begin{center}
\begin{tabular}{lrrrrrrr}
\toprule
&1&$z$&$z^2$&$z^3$&$z^4$&$z^5$&$z^6$\\
\midrule
Retained points $R$&16&168&372&312&114&18&1\\
Sums per slot $J_0$&0&104&364&376&146&22&1\\
Points with a zero $W$&16&168&344&248&68&6&0\\
\bottomrule
\end{tabular}
\end{center}
To reproduce these counts enumerate $\{0,1,2,*\}^6$ with $*$ any
ordinary coordinate. A retained word with $i$ ordinary coordinates
contributes $z^i$ to $R$, also to $W$ if it contains 0, and to the
addition count of each slot having both star sums. A group of
$\ell>1$ live leaves adds $(\ell-1)z^{i-1}$ when its omitted center
has type $*$. Filling that center with an ordinary point preserves
the group and can only help other slots. Thus each needed projection
is charged once.

The same four transformed blocks serve both orientations in a slot,
since the active slot pair of each ordered digit is fixed. Extending
one digit axis from $t$ entries to $t+1$ supported entries costs
$t-1$ additions per fibre. At odd $t$ at most one scale is needed
per fibre, either on an exceptional digit or on the sum. Let
$o=t\bmod 2$. Telescoping the four increases of the block volume gives
the following forward budget per slot and total budget on side $qk$
with ordinary point products of side $k$:
\[
 \begin{aligned}
 L&=J_0+4(t-1+o)((t+1)^4-t^4),\\
 C(t,k)&=k^2\big[R(2k-1)+3L+R-q^2+oW\big].
 \end{aligned}
\]
The transpose adds $R-q^2$ sums by the live-wire argument of
Section~\ref{sixcase}. Unused wires may be dropped first. All test
inputs matter since products span the output space. The product
weight costs at most one combined constant scale per affected point.
The identity lifts to square blocks by bilinearity, with $Rk^3$
variable products.

\paragraph{Edges and exact finite verification of Theorem~\ref{cycles}.}
For a box of shape $(x,y,z)$ with operation count $T$,
write $E=T+xz$ for its shifted bill. These bills add
over any disjoint partition of the triples, including the cost of
merging useful outputs. To handle an edge use the following
recurrence. Here $a,b,c$ locally denote the floors of the
three half sizes and $v=xyz-8abc$.
\[
 E(x,y,z)=\min\{2xyz,\ 7E(a,b,c)+5(ab+bc+ca)+2v\}.
\]
Omit the second option when any half vanishes. This uses one
standard split on $(2a,2b,2c)$ and direct multiplication on the
remaining triples. The split pays $5,5,8$
additions, and shifting costs changes 8 to $8-7+4=5$.

For each distinct core side $s=2t^2k$, $20\le t\le48$, $4\le k\le16$,
retain the least $C(t,k)$. For a given $n$ consider the four largest
distinct sides below $n$ and the four smallest at least $n$.
For $s\ge n$ charge the full padded core. For $s<n$ put $d=n-s$ and pay
\[
 C(t,k)+s^2+E(d,n,n)+E(s,d,n)+E(s,s,d)-n^2 .
\]
The three boxes are disjoint, partitioned by the first coordinate
outside the core. Take the cheapest of these eight constructions
as $U(n)$. The restriction to eight choices just specifies an upper bound.

The verifier enumerates all 24,573 integers from $8192$ through
$4(8192-1)=32764$. The entries below are upper bounds with denominator
10,000. The maximizing order of each ratio is 8255, where
$U=293\,705\,264\,469$ and $(t,k)=(32,4)$.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Reference additions &18&15&12\\
\midrule
$10000\,U(n)/H(n)$ &7583&7959&8373\\
$10000\,(U(n)+(205/16)n^2)/D(n-1)$ &7600&7978&8395\\
\bottomrule
\end{tabular}
\end{center}
For a direct integer check replace $D(s)$ by
$7^j s^2(2s+(c-1)2^j)/8^j$ at its first minimizing depth
and cross multiply. In every column the second row times $48/49$
is below the first row. It remains to explain the factor $48/49$.

\subsection{The bound at arbitrary orders}
Above 32764 use the order-four, 48-product formula of
\cite{dps,lille} in the representation printed in
Appendix~\ref{cert}. Two Strassen levels need 49 products.
The extra work in the maps is the price of replacing them.
With $m=\lceil n/4\rceil$ the new cost is at most
$48U(m)+410m^2$. Set $\lambda=410/(48-16)=205/16$ and
$V(n)=U(n)+\lambda n^2$. Then
\[
 V(n)\le48V(m),\qquad D(n-1)\ge D(4(m-1))=49D(m-1).
\]
The shift by one absorbs the rounding. Each step reduces the
ratio $V(n)/D(n-1)$ by a factor at most $48/49$ relative to
its child. After one or more steps the first row of the table
therefore bounds this ratio. If the bound is $\beta$, then
$U(n)\le\beta D(n)-\lambda n^2\le\beta H(n)$ since
$\lambda\ge c\beta$. This proves Theorem~\ref{cycles}.
The uniform result uses both the finite torsor construction
and the inherited order-four formula.

\section{A common leaf size and an earlier stopping point}
At order 8192 we took $t=k=16$, giving $2t^2k=8192$.
Inside each point we used one Strassen split to reach side
eight. Here is the exact convention for that split.
On a row-major tuple $(a,b,c,d)$ prepare the two sums
$(u,v)$ in the indicated slot, retaining $a,d$. Then put $h=a+d$.
Use the output test paired entrywise with the result.
\[
\begin{array}{c|c|c}
 & (u,v) & \text{seven forms}\\ \hline
 A &(c+d,a+b)&(h,u,a,d,v,u-h,v-h)\\
 B &(a+b,c+d)&(h,a,u-h,v-h,d,u,v)\\
 Z &(a+c,b+d)&(h,u-h,v,u,v-h,d,a)
\end{array}
\]

Read one form from each slot in each of the seven positions,
multiply and sum. Expansion gives the tested two-by-two product.
The preliminary sums commute with the transformations on the
other digits, so we form them before expanding the grid.
The implementation also evaluates some sums with padded zeros.
Counting those gives 284,939,564,096 operations against
379,244,081,472 for Strassen down to the same side eight.
Both use the same 32-lane routine with two entries per lane.

\begin{center}\small
\begin{tabular}{lrr}
\toprule
Order 8192 & GPU ms & Largest relative error\\
\midrule
Six cyclic torsors &2992.20&$2.14\cdot10^{-5}$\\
Strassen to side eight &4163.12&$6.84\cdot10^{-5}$\\
Three levels, MPS leaves &497.28&$4.60\cdot10^{-6}$\\
Direct MPS &816.12&$1.63\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\end{center}
The errors are rounded upwards. MPS denotes Metal Performance
Shaders. We used resident FP32 matrices on an Apple M5 with fast
math and reduced precision off. Use NumPy's default generator
with seeds $8192+j$ for $j=138927,381719,573047$ and standard
normal FP32 entries, drawing $A$ then $B$ in panels of 128 rows. Warm each method once, check the full warmup
against FP64 and time four rounds per pair. Use each method
once in each position and each ordered neighbour pair once
per input. GPU time includes every transform and gap from the
first GPU start to the last GPU completion. All timing columns
in this paper give separate medians. For paired savings we
take the median of $1-x/y$ for candidate time $x$ and control
time $y$ within a round.

Against the deep tree we saved $24.87\%$ of the arithmetic
and $27.95\%$ of the GPU time. With three levels the library
gets matrices of side 1024. The cycle took 6.03 times as long
as this control in paired rounds. The important choice was
how much of the multiplication to leave to a good dense kernel.

\paragraph{Would a larger grid help?}
In a separate experiment we used nine coordinates to pack the
27 terms of a three-by-three product \cite[Section 11]{long}.
At order 3072 we saved $28\%$ of classical scalar multiplications
and still took 10.02 times as long as the six-coordinate program.
With $t=4$ and point side 16 we ran eight rounds on each
of three Gaussian pairs (seeds 712309, 812357 and 912413).
The GPU medians were 1676.39 and 166.05 ms. Memory pressure
rose on the first pair. Omitting it gives a ratio of 9.97.
On the first pair a separate timing pass charged 712 ms to
input sums and 742 ms to output sums, against 317 ms for the
point kernel. This motivates a different use of translations.

\section{Keeping the large products intact}
Suppose we divide an order-10240 matrix into twenty blocks on
each side. Each block is now $512\times512$. Can we keep
products that large and still exploit the regularity of a
cyclic arrangement?

\subsection{From a tensor to a list of batches}
We take the rational LITA decomposition \cite{lita} with ten
ordinary positions and one closing position. We restore the
six products removed by fixing a pair and set the free origin
to zero. In trace notation the identity reads
\[
 \operatorname{tr}(ABC)=\sum_{i=1}^{3990} f_i(A)g_i(B)h_i(C)
\]
for three lists of linear forms on $20\times20$ matrices.
Here $C=Z^{\mathsf T}$. Apply the same similarity $X\mapsto
HXH^{-1}$ in each slot, where
\[
 H=\begin{pmatrix} I&0\\ J/16&I\end{pmatrix}
\]
and $J$ is the ten-by-ten matrix of ones. The adjacent factors
$H^{-1}H$ cancel under the trace. This changes the sums we
have to evaluate while preserving the result.

The coefficient test is simple to state even for so many terms.
For each triple of matrix units $E_{ab},E_{cd},E_{ef}$ the
sum of the three forms multiplied termwise must equal
$\delta_{bc}\delta_{de}\delta_{fa}$. Clearing denominators lets
us check all $20^6$ coefficients with integers. The programs
in \texttt{check\_wide\_lift.py} perform this test. The argument
below uses only the grouping of the terms. The full linear
programs and the derivation of the grouping are documented in
the accompanying implementation and in \cite[Sections 13--14]{long}.

An ordinary triangle contributes 16 products. Attaching the
closing position to a pair also gives 16. A pair of opposite
directed paths contributes 24. Each ordinary position has 26
boundary terms, and ten terms remain at the centre. Thus
\[
 16\binom{10}{3}+(16+24)\binom{10}{2}+26\cdot10+10=3990.
\]
Number the ordinary positions modulo ten. Keep the closing
position fixed. Translate all entries of a row in the next table
by the same $j$, starting with zero and stopping just before
the indicated period. Write $T(v)$ for all triples in the string
$v$ and $E(v)$ for all pairs. A path entry includes both directions.
\begin{center}\small
\begin{tabular}{rllll}
\toprule
Period & Triangles & Closing pairs & Paths & Size\\
\midrule
10&$T(01236)\setminus\{012\}$&---&---&144\\
10&017&$E(017)$&$E(017)$&136\\
5&027,257,024,579&02,57,27&27&136\\
2&---&---&02,24,46,68,08&120\\
\bottomrule
\end{tabular}
\end{center}
For example, adding five exchanges 027 with 257 and 024
with 579. The pair 27 maps to itself. A sixth batch in this
row would repeat the first. Sorting the entries after each
shift gives 120 different triangles, 45 different closing
pairs and 45 different path pairs. This checks coverage.
The four rows give 27 batches. Two more batches of 130 and
140 products handle the boundary and centre.

The torsor does real work here. A template tells us which
operands are needed together. Translation moves the operands
and their dependencies together. We can bound a temporary
array by the largest batch, 144 blocks, even though the
complete list contains 3990 products. The decomposition fixes
the product count. The grouping determines which sums can
be used again while they are still available.

\subsection{The two-GiB constraint}
At this order each block occupies one MiB. Keeping all shared
sums needs 2602 MiB for the complete schedule. We wanted to
keep both matrices and the answer resident and use less than
2048 MiB. We could split the output into strips, but then
we would pack the right side repeatedly.
In each input map we cut the computation where the common
sums give way to the sums for a particular batch. There are
$4d(d-1)+12d+7=487$ intermediate blocks here for $d=10$.
They have very different uses. For every
ordered pair of distinct ordinary labels, four of them depend on
a small set of raw input blocks. This gives $4\cdot10\cdot9=360$
blocks on each side. An individual expression in this group reads
at most seven raw blocks. Some of the other expressions read more
than two hundred. We keep the other 127.

Here is the construction in terms of the linear programs of
the cyclic lift. In each input program mark the 360 ordinary
off-diagonal outputs at the cut. Start at the unmarked outputs
and follow dependencies back to the raw inputs. Evaluate the
resulting subprogram once. Next, for each of the 29 batches, start
at the marked outputs it uses, take the union of their ancestors
and evaluate each gate of this union once in its original order.
Feed those values and the required unmarked values into the original
batch program. Traverse the batches in their original order and
leave the transpose program unchanged.

Induction on the gate order gives the same operands at every use.
The induction also works in floating point provided the same
operations are rounded in the same way. We checked this at the
level of generated source by assigning the same identifier to
identical expressions. The initial identifiers encode the raw
addresses. Each subsequent identifier records the operator,
constants, signs and ordered arguments. Substituting the stored
values at their uses gave identical identifiers for all
$2\cdot3990$ packed expressions. The product and reconstruction
kernels were unchanged.

The first 144 blocks of the output can now hold the result of any
batch. Number the blocks from zero and store the two sets of 127
values in $[144,271)$ and $[271,398)$. The last two blocks are
unused until reconstruction. Each batch reads its inputs before
writing its result. All 487 output accumulators are separate.
After the last batch, the reconstruction can overwrite all 400
output blocks. Two workspaces of 144 blocks each for the leaf
operands bring the total to
\[
             1200+487+2\cdot144=1975\ \mathrm{MiB}.
\]
The 1975 MiB figure is the space D2 needs. We allocate a
slightly larger common pool for the two-method trial.

The two new input programs use 22165 scalar gates per position in
place of $8809+8356$. We call the schedule with the twofold unroll
request D2.

The same kernel multiplies the packed pairs on both sides
of the comparison. Three outer Strassen levels give 343 pairs
of side 1280. The cyclic schedule gives 3990 of side 512.
Each 32-lane group holds a $32\times32$ output tile. Within
each $16\times16$ subtile, apply the seven-product split to
eight-by-eight fragments, accumulate each of the seven results
over the inner tiles, then take the output sums once. Linearity
allows us to delay those sums. Both programs thus use a
Strassen step in registers.

\paragraph{Accounting for repeated work.}
Write $m=512$ and $h=m/2$. One packed pair costs $14h^3$
for the seven products, counting the first accumulation into
zero. Each group forms its own five input sums on each side,
so each sum is repeated $m/32$ times across the other axis.
The output adds eight more sums per position. The test map
costs $8356+3990-400$ by transposition. Including both inputs,
the outer maps therefore cost $34111m^2$. The whole bill is
\[
 3990h^2(14h+10m/32+8)+34111m^2=990\,047\,371\,264.
\]
Rebuilding the local sums costs $5000m^2$ of this total.
We can now ask what that extra arithmetic bought us.

\section{GPU timings for complete products}
\subsection{Keeping all the shared blocks}
Before imposing the two-GiB limit we tried the schedule that
keeps all 487 shared values per input. This gives us a chance
to compare the same outer tensor with two different inner
kernels, and to put the system library in the same experiment.

At order 10240 we ran eight methods on the same resident FP32
inputs. The table gives the GPU medians and the paired saving
of the cyclic register program over each control. The balanced
control uses one Strassen split and the order-four formula in
the appendix before the register step. The two other methods
were four ordinary Strassen levels with and without the
register step. Both took longer than the three-level versions.

\begin{center}\small
\begin{tabular}{lrrr}
\toprule
Method & GPU ms & Saved & Cyclic wins\\
\midrule
Direct MPS &1460.84&48.72\%&24/24\\
Three levels, MPS leaves &850.11&12.88\%&22/24\\
Three levels, register split &814.08&7.56\%&21/24\\
Balanced, register split &776.25&4.85\%&17/24\\
Cyclic, MPS leaves &784.39&5.19\%&19/24\\
Cyclic, register split &747.30&---&---\\
\bottomrule
\end{tabular}
\end{center}
The same program saved $48.72\%$ against the library call
and $4.85\%$ against the balanced formula. At 9216 the related order-18 lift saved only
$3.58\%$ against three levels with the register split and won
14 of 24 rounds.

For each order use the FP32 Gaussian protocol below with seeds
equal to the order plus 193813, 483953 and 748651. After one
warmup each, run eight rounds per pair, balancing positions
and ordered neighbours. Check each warmup against FP64.
Memory pressure rose in all three runs at 10240. The next
experiment changes both programs and the memory budget.
Its percentages cannot measure the effect of recomputation alone.

\subsection{A fresh test below two GiB}
Our control packs the full right input of an outer group and
takes the left input and output in two strips of 640 rows.
We call it HS2. We tried unroll hints of two and four for
both families. On each of three development inputs we chose
the fastest setting by median time on the other two. Every
choice was two on both sides. The two-strip program had
replaced a four-strip control. We then froze both programs.

Use resident FP32 inputs on the M5, 256 threads per threadgroup,
with fast math and reduced precision disabled. Draw $A$ then
$B$ in panels of 128 rows using NumPy's \texttt{default\_rng}
and FP32 standard normals. Start afresh at each seed in the
table. Include packing, products and reconstruction in the
GPU interval. Start the wall clock at command buffer creation
and stop at completion. Exclude compilation, host transfers
and validation from both.

We tested three fresh pairs with Python 3.14.6 and NumPy 2.4.4 on macOS 26.4.1.
Both methods shared a 1993.25 MiB pool. After one warmup per method, we ran four pairs of rounds.
Within a pair the two methods exchanged places. Each method
therefore ran first four times and second four times.

\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
Seed & D2 ms & HS2 ms & GPU saved & Wall saved & GPU wins\\
\midrule
20261222 &926.31&1057.04&$9.74\%$&$9.72\%$&8/8\\
20261223 &981.32&1082.55&$10.32\%$&$10.12\%$&7/8\\
20261224 &953.33&1092.10&$11.70\%$&$11.99\%$&8/8\\
\midrule
Pooled &962.51&1079.12&$10.83\%$&$10.59\%$&23/24\\
\bottomrule
\end{tabular}
\end{center}

The millisecond columns give GPU medians. On the wall clock the
pooled medians were 964.67 and 1083.02 ms, again with 23 wins
for D2. We retained all rounds. Memory pressure rose during the
first and third trials. The machine also ran other work, including
CPU checks. We did not control clock frequencies. The 24 rounds
measure repeated calls on three inputs, not 24 independent draws.
The change in absolute times between sessions is one reason to
compare calls within a round.

After timing, we replayed each method and checked that its output
agreed byte for byte with its warmup. For every panel of 256 rows
and 512 columns we computed the reference product in FP64 using
the original FP32 entries. We accumulated the squared errors over
all $104857600$ entries and divided their square root by the
Frobenius norm of the reference. The acceptance threshold was
$2\cdot10^{-4}$. The largest relative errors were
$3.53\cdot10^{-5}$ for D2 and $7.29\cdot10^{-6}$ for HS2.
Both passed, but the factor of almost five between them matters
if accuracy is the limiting resource. The test does not bound
the error for arbitrary inputs.

\paragraph{The scope of the comparison.}
The outer formula saves work, but it does not tell us which
values to keep. The register kernel itself uses Strassen.
On a small ternary check at 1280 the four-strip Strassen
control won all eight rounds. At 10240 even the arithmetic
ordering changes if we allow six ordinary Strassen levels
with classical leaves. They cost 978,210,534,400 operations,
below D2's 990,047,371,264. The advantage we measured belongs
to the complete schedules at the tested order.

\subsection{Why the order matters on NVIDIA}
On an RTX A6000 the first result went the other way. At order
10240 two-strip Strassen won every round on both cards. We had
kept the two outer schedules and changed the leaves. Each CUDA
thread now handles one scalar position in a row-major linear map.
Both schedules call batched cuBLAS in FP32, so neither uses the
extra Strassen step in registers. We also time a single cuBLAS
call on the original matrices.

What did we save inside the library? Strassen splits each
of its 343 products into two strips along the rows. Counting
scalar multiplications in the classical products gives
\[
  \frac{3990(n/20)^3}{686(n/16)(n/8)^2}
  =\frac{3990\cdot 8^3}{343\cdot20^3}
  \simeq 0.7445.
\]
This $25.55\%$ saving concerns the leaves of the order-20
construction. The $24.17\%$ theorem concerns a different tensor
and counts additions as well.

CUDA events between launches explain the loss at 10240.
D2 spent 44.5 ms in the products against 61.9 ms for HS2.
Forming the operands and reconstructing the answer took about
43.3 ms against 20.1 ms. We saved 17 ms and spent 23 ms to do it.
These are sums of stage medians from seven diagnostic passes
on zero-filled buffers after a warmup. Counting the explicit
reads and writes in the maps gives 24.12 GB for D2 and 11.15 GB
for HS2. Cache traffic and register spills are outside that count.

Doubling the order quadruples the number of entries in those
maps and multiplies the work in the products by eight. We kept
the batch lists fixed and enlarged the blocks. This also enlarged
the workspace. At 20480 a single FP32 matrix already takes
1600 MiB, so the two-GiB question belongs to the earlier experiment.

\begin{center}
\small
\begin{tabular}{rr rrr rr}
\toprule
& & \multicolumn{3}{c}{Median GPU time (ms)} &
\multicolumn{2}{c}{D2 saving against}\\
Order & Card & D2 & HS2 & Direct & HS2 & Direct\\
\midrule
10240 & 0 & 93.8 & 88.5 & 90.4 & $-5.78\%$ & $-4.38\%$\\
10240 & 1 & 94.0 & 89.0 & 90.8 & $-5.59\%$ & $-3.98\%$\\
20480 & 0 & 563.6 & 626.9 & 736.6 & $10.05\%$ & $23.38\%$\\
20480 & 1 & 568.2 & 629.7 & 743.6 & $9.90\%$ & $23.62\%$\\
30720 & 0 & 1760.5 & 2083.0 & 2560.9 & $15.41\%$ & $31.15\%$\\
30720 & 1 & 1768.4 & 2102.1 & 2578.0 & $15.90\%$ & $31.42\%$\\
40960 & 0 & 4014.4 & 4992.8 & 6181.0 & $19.47\%$ & $35.05\%$\\
\bottomrule
\end{tabular}
\end{center}

Each card is an RTX A6000 on the same host. Direct means
cuBLAS on the full matrices. We used CuPy 14.3.0 with cuBLAS
12.9.2.10 and disabled TF32. Inputs were resident FP32 matrices
with independent standard normal entries. For each pair we ran
all six orders of the three methods once in a shuffled sequence
after warmup. CUDA events enclose the entire product, including
all maps. Savings are medians of $1-t_{\rm D2}/t_{\rm other}$
within a round. At 10240 each card used three pairs. Each larger
row uses one pair, with a different seed on the second card.

Before timing, we checked every entry against an FP64 product
using the same relative Frobenius criterion as on the M5.
After timing, a further call had to reproduce the error norm.
At 40960 we computed the reference in $4096\times8192$ tiles
and kept it in host memory. Reference transfers and checks were
outside the timed interval. At this order the relative errors
were $4.91\cdot10^{-5}$ for D2, $1.03\cdot10^{-5}$ for HS2
and $2.56\cdot10^{-6}$ for direct cuBLAS.

D2 won all 30 rounds at the three larger orders against both
controls. At 40960 the median times were about four, five and
six seconds. These timings describe one input pair on one card.
The two cards shared a host running other jobs, and some runs
overlapped. The second card gave a separate check at 20480
and 30720.

\section{What the two constructions share}
In the six-torsor construction, two terms with different codes
can describe exactly the same contraction. Once we identify
them, a choice of signs removes both. We can price the remaining
work even at an awkward order such as 8255, where the ratio to the lower bound
is largest in the finite check. The order-four recursion then
extends the bound to arbitrarily large matrices.

In the order-20 construction the list of 3990 products is fixed.
The freedom lies in deciding which products to compute together.
At order 10240 each shared block costs one MiB to keep. Four
values for each ordered pair of distinct positions give 360
blocks on each input, all cheap to recover. Recomputing them
lets us leave the output whole. The comparison with two-strip Strassen
includes the repeated additions and the final reconstruction.

The CUDA runs put a price on the choice of batch. The cost of
moving the sums matters most at the smaller order. At larger
orders the time inside the dense kernels matters more. We chose
those larger tests after seeing the loss at 10240. They compare
fixed schedules at selected sizes. A different Strassen depth,
strip count or kernel could move the crossing point.

\paragraph{Reproduction.}
The \href{https://github.com/sashakolpakov/t-two/blob/main/REPRODUCING.md}{experiment guide}
links the circuits, timing records and verification scripts.

\clearpage
\appendix
\section{The order-four circuit}\label{cert}
For each slot $A,B,C$ start with wires 1 through 16 in row-major
order. Each token before the equals sign creates one new wire, starting
at 17. For example \texttt{-17+9} adds the negative of wire 17 to wire 9.
The prefixes \texttt{h} and \texttt{t} multiply a wire by $1/2$ and 3.
After the equals sign read 48 signed wire numbers in term order.
Thus the following lists define the coefficient matrices without
any external tensor file.

\begingroup\linespread{0.96}\footnotesize
\begin{verbatim}
A
2+11 8-13 9+15 7-12 1+14 17-18 4-6 4+6 9-15 17+18
1-14 7+12 12-15 7-9 9-14 4+14 4+7 6-12 1+15 1+6
11+13 8-11 11-16 20-21 2-8 5-11 10-13 2+16 24+25 3+8
8-10 3+13 27+28 8+11 2+5 2+8 19+23 2-13 11-13 2+13
h19 h37 57-58 h20 h38 60+61 29-39 h22 h40 64+65
h23 h41 -67-68 h30 h42 70+71 -31+43 32+44 h26 h45
-75+76 h33 h46 -78-79 34+47 h35 -33+46 -60+61 h29 h48
-82-86 h49 75+88 30-42 -34+47 h28 h50 92-93 h32 h36
h51 -96+97 h24 h52 -99+100 h53 64+102 67-68 h27 h54
-105-106 -64+102 h25 h55 109-110 h21 h56 -112+113 -112-113 h34
57+58 75-88 -75-76 h44 -95+120 -36-51 31+43 -64+65 35-48 -105+106
h39 85+127 109+110 -99-100 92+93 h31
=
59 62 63 66 69 72 73 74 77 80
81 82 83 84 85 87 89 90 70 91
94 -95 98 101 103 104 107 108 111 114
115 -116 117 118 119 121 122 -96 123 124
125 126 128 -78 129 130 131 132
\end{verbatim}
\begin{verbatim}
B
12-16 1-9 2+6 7+15 4-8 5-13 10+14 3+11 7-15 17-21
18+22 19-23 2-6 20-24 1+9 19+23 12+16 20+24 18-22 17+21
3-11 25+26 29-30 5+13 31-32 25-28 10-14 33-34 29+35 4+8
27+33 31+36 h37 h38 49-50 h27 h28 52+53 -14+15 h17
h39 56-57 h40 h41 59+60 1+2 h6 h7 -63+64 -13+16
h18 h42 67+68 9+12 -5-6 12+67 h24 72-73 -9+10 h43
57+76 -15+56 h23 78+79 9-12 h19 h44 -82+83 2+3 2+67
86+73 -63-64 h45 76-89 h20 16-91 h22 92+93 1-2 52-53
91+60 h26 h35 -98+99 h46 -83-101 -67+50 -49-68 h30 h36
105+106 h47 -101+108 -6-91 110-93 h32 h34 -112+113 -56-89 h48
91-116 15-16 1+4 -1+82 h21 120-121 7+8 -82-108 -11+12 -98-99
15+16 9+56 128-79 -105+106 -59+116 112+113 7-82 133-121
=
51 54 55 58 61 62 65 66 69 70
71 74 75 77 80 81 84 85 87 88
90 94 95 96 97 100 102 103 104 107
109 111 114 115 117 118 119 122 123 124
125 126 127 129 130 131 132 134
\end{verbatim}
\endgroup
\clearpage
\begingroup\linespread{0.96}\footnotesize
\begin{verbatim}
C
1+5 4+16 8+12 9+13 2-14 3-7 6-10 11-15 2+14 3+7
6+10 11+15 17+20 18+19 21-23 22+24 21+23 18-19 22-24 4-16
17-20 9-13 1-5 8-12 9+10 25+27 26+28 29+30 5-8 31+32
1-4 2+3 9-10 34+35 14+15 29-30 5+8 25-27 38-39 33-37
34-35 36-40 38+39 14-15 26-28 36+40 31-32 33+37 11-12 65-41
h42 h43 -67+68 h44 69+70 h46 45-72 -47+48 h50 -49+75
t9 -77-13 78+17 79-19 80-36 -6-7 82-45 t8 -84-12 85-18
86-22 87-28 h52 51-89 t10 -6+91 92-21 93-24 94-26 6-7
96+53 t4 -98-16 99+17 100+19 101+38 h54 75-103 h55 104-105
3+4 h56 107+108 103-105 h57 110+111 13-16 113-51 -41+111 -11-12
116-49 h58 72-118 h59 119+120 13+16 122-60 t3 124-7 125+21
126-24 127+27 h61 -108-129 h62 130-131 h63 53-133 3-4 h64
135+136 t14 2-138 139+20 140-23 141+39 70-60 118+120 144+133 t5
1+146 147+20 148+23 149-25 -129+131 151-136 47+48 67+68 154-89 t15
11-156 157-18 158+22 159+40
=
66 71 -8 73 74 33 32 -4 76 -29
3 81 5 83 88 -37 90 -10 95 -35
97 102 31 106 109 112 114 115 117 121
123 128 132 134 137 -34 -14 142 15 143
9 145 -30 150 152 153 155 160
\end{verbatim}
\endgroup

\paragraph{Finite certificate.}
Let $X_{si}$ be twice the coefficient matrix of output $i$ of program
$s$, and $N_{si}=\sum_{ab}(X_{si})_{ab}^2$. The following integer
identities can be checked by substitution. Use doubled coordinate
vectors for the initial wires and exact integer halving for \texttt{h}.
For all $1\le a,b,c,d,e,f\le4$ the 4,096 entries satisfy
\[
 \sum_{i=1}^{48}(X_{0i})_{ab}(X_{1i})_{cd}(X_{2i})_{ef}
 =8\delta_{bc}\delta_{de}\delta_{fa}.
\]
This proves the trace identity coefficient by coefficient.

\paragraph{Cost.}
The three programs use respectively $(80,36),(88,30),(120,24)$ sums
and scales. For the test program with $a$ sums and $s$ scales, reverse
accumulation sends $2a+s+48$ contributions to $16+a+s$ live wires.
All wires occur, and the first contribution to each is free, so the
transpose uses $a+32$ sums and $s$ scales. Transposing the final index
pair is a permutation. The combined cost is $116+118+144+32=410$.
\end{document}